\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[width=153mm,height=239mm,centering]{geometry}
\usepackage{amssymb,tikz,lmodern}
\usepackage[hidelinks,pdfauthor={Hugejile Liang},pdftitle={A sharp lower bound for inscribed squares in tubes around arcs of positive reach}]{hyperref}
\definecolor{ink}{HTML}{183A50}\definecolor{sea}{HTML}{006F69}\definecolor{clay}{HTML}{AA401C}
\newtheorem{thm}{Theorem}\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}
\newcommand{\R}{\mathbb R}\DeclareMathOperator{\reach}{reach}\DeclareMathOperator{\dist}{dist}
\newcommand{\key}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\begin{document}
\title[Inscribed squares in tubes around arcs]{A sharp lower bound for inscribed squares\\ in tubes around arcs of positive reach}
\newcommand{\authorfullname}{Hugejile Liang}
\author[Hugejile Liang]{\protect\authorfullname}
\begin{abstract}
Suppose a Jordan domain contains the open $r$-tube about a simple arc and lies in its open $R$-tube. We give a sufficient inequality on $r$, $R$ and the reach of the arc that guarantees an inscribed square of side at least $\sqrt2\,r$. For fixed tube radii and prescribed reach, the bound is uniformly sharp when the centerline may be arbitrarily short, even among nonconvex domains whose boundaries fail Liouville regularity. A normal disk estimate excludes an interval of circumradii while the arc is contracted. We also construct a domain with a deep inlet for which no smooth reference curve meets the curvature-dependent proximity bounds of Matschke or Chambers.

\end{abstract}
\maketitle
\section{Statement and range of the estimate}\label{sec:1}
The square peg problem asks whether every Jordan curve inscribes a square. Quantitative variants ask how large a square can be guaranteed when the curve is confined to a prescribed region. Matschke~\cite{M} treats several annuli, and Chambers~\cite{C} studies proximity to smooth curves. We use nested tubes about an arc, which can follow a long bend through a nonconvex domain. We use the parity method of~\cite{M,C}. The key estimate in Lemma~\ref{gap} excludes an interval of circumradii uniformly over all subarcs, since restricting an arc preserves its intrinsic distances. This lets us shorten the arc without losing the parity count at the chosen scale.

For a compact set $K\subset\R^2$, put $d_K(x)=\dist(x,K)$ and $T_s(K)=\{x:d_K(x)<s\}$. The reach of $K$ is the supremum of the $s$ for which each point of $T_s(K)$ has a unique nearest point in $K$. An arc is a homeomorphic image of $[0,1]$. An inscribed square has four distinct vertices on the boundary. Its sides need not lie in the domain.
\begin{thm}\label{main}
Let $0<r<R$, let $\tau\ge R+r$, and let $K$ be a compact arc of reach at least $\tau$. Suppose a bounded Jordan domain $\Omega$ satisfies
\[
 T_r(K)\subseteq\Omega\subseteq T_R(K),\qquad
 R\le F_\tau(r):=\tau-\sqrt{(\tau-3r/\sqrt2)^2+r^2/2}.
\]
Then $\partial\Omega$ inscribes a square of side at least $\sqrt2\,r$. For each admissible triple $(r,R,\tau)$ the constant $\sqrt2$ cannot be increased uniformly over these arcs and domains.
\end{thm}
\noindent In particular, $R=2r$ is allowed when $\tau\ge(2+3/\sqrt2)r$. This follows by squaring the inequality, which for $R=2r$ becomes $(3\sqrt2-4)\tau\ge r$. Thus the choice $\tau=3R$ satisfies the hypothesis.
More generally, $F_\tau(r)/r$ tends to $3/\sqrt2$ as $\tau/r\to\infty$, by rationalizing the expression for $F_\tau(r)$.

Only the side-length bound is claimed sharp. The admissible thickness and reach thresholds may admit improvement. Section~\ref{sec:4} proves sharpness with short arcs. Sections~\ref{sec:5}--\ref{sec:6} treat long U-shaped arcs, for which the same bound need not be optimal.

\newpage\section{The geometric estimate}\label{sec:2}
Two consequences of positive reach will be used. First, each closed subarc of $K$ has reach at least $\tau$. Indeed, the metric characterization of Boissonnat, Lieutier and Wintraecken~\cite{BLW} gives, for $0<a<\tau$,
\[
 d^{\rm int}_K(p,q)\le 2a\arcsin\bigl(|p-q|/(2a)\bigr)\quad (|p-q|<2a).
\]
Every path in $K$ joining $p$ to $q$ traverses their intervening subarc in order, possibly with backtracking. Taking partitions shows that its length is at least the length of that subarc. Hence intrinsic distance is unchanged on restriction to any subarc, and the converse characterization gives reach at least $a$ for every $a<\tau$. A singleton has infinite reach.

Second, suppose $\reach E\ge\tau$, $m=d_E(z)\in(0,\tau)$ and $q$ is the projection of $z$. For $n=(z-q)/m$ the disk $B(q+\tau n,\tau)$ misses $E$. This follows from the normal ray property~\cite[Theorem 4.8]{F} by passing to the limit along the ray from $q$ through $z$.
\begin{lem}\label{gap}
If $\tau\ge R+r$ and $R<F_\tau(r)$, there is a $b\in(0,r)$ depending only on these three parameters such that no nonempty compact $E$ of reach at least $\tau$ admits a square of circumradius $\rho\in[b,r)$ with all four vertices in $\{r\le d_E\le R\}$.
\end{lem}
\begin{proof}
Let $z$ be the center of such a square with $0<\rho<r$. Then $0<m=d_E(z)\le R+\rho<\tau$, since $z\in E$ would put every vertex too close to $E$. With $q,n$ as above, choose one of the four radial unit vectors $u$ with $u\cdot n\ge1/\sqrt2$. Put $x_\pm=z\pm\rho u$. We have
\[
 r^2\le d_E(x_-)^2\le |x_--q|^2\le m^2-\sqrt2 m\rho+\rho^2,
 \qquad m>\sqrt2\rho.
\]
Put $w=q+\tau n$. The empty disk and $d_E(x_+)\le R$ imply
\[
 (\tau-R)^2\le |x_+-w|^2\le (\tau-m)^2-\sqrt2(\tau-m)\rho+\rho^2.
\]
The last quadratic is convex in $\tau-m\in[0,\tau-\sqrt2\rho]$. Its maximum on that interval occurs at an endpoint. Consequently
\[
 (\tau-R)^2\le\max\{\rho^2,\ (\tau-3\rho/\sqrt2)^2+\rho^2/2\}.
\]
The first entry is strictly smaller than $(\tau-R)^2$ since $\rho<r\le\tau-R$. At $\rho=r$ the second entry is strictly smaller by hypothesis. Continuity excludes the entire interval $[b,r)$ for some $b<r$, uniformly in $E$.
\end{proof}
The uniformity allows the location and length of the arc to change. In particular, the estimate remains valid when the whole arc contracts to one point.

\section{Counting squares above the excluded interval}\label{sec:3}
\begin{proof}[Proof of the existence assertion in Theorem~\ref{main}]
Assume $R<F_\tau(r)$. Take $b$ as in Lemma~\ref{gap} and write $K=\gamma([0,1])$, with $\gamma(0)=0$ after translation. Start with the signed distance $f$ to $\partial\Omega$, negative inside, and set $h=(r+R)/2$.

\key{Deformation}Interpolate linearly from $f$ to $d_K-h$. Off the shell $r\le d_K\le R$ the signs agree strictly. Next use $d_{K_t}-h$, where $K_t=\gamma([0,1-t])$, $0\le t\le1$. The arcs vary continuously in Hausdorff distance by uniform continuity of $\gamma$, so their distance functions vary uniformly. The terminal function is $|x|-h$. Finally interpolate linearly to
\[
 g(x)=x_1^2+\lambda x_2^2-h^2,\qquad 1<\lambda<(h/r)^2.
\]
The zeros in this last step stay in $r\le|x|\le R$. By Section~\ref{sec:2} no intermediate zero set inscribes a square of circumradius $b$.

\key{The terminal count}For $H=\mathrm{diag}(1,\lambda)$, $u=(\cos\theta,\sin\theta)$ and $v=(-\sin\theta,\cos\theta)$, subtract the equations for opposite vertices $z\pm\rho u$ and $z\pm\rho v$. This gives $z^THu=z^THv=0$, hence $z=0$. The remaining conditions are $\cos(2\theta)=0$ and $\rho^2=2h^2/(1+\lambda)>r^2$. Modulo $\pi/2$ there is exactly one solution. It is transverse. The two differences have independent derivatives in $z$, the difference of the pair sums has nonzero derivative in $\theta$, and the total sum has nonzero derivative in $\rho$.

\key{Parity}All zero sets lie in a common open disk $B(0,M)$. Centers and circumradii of their squares are strictly bounded by $M$. Over the compact four-manifold with corners
\[
 X=\overline B(0,M)\times[b,M]\times(\R/(\pi/2)\mathbb Z)
\]
take the four function values at $z+\rho i^je^{i\theta}$ for $0\le j<4$, identifying the plane with $\mathbb C$. Let $P(v_0,v_1,v_2,v_3)=(v_1,v_2,v_3,v_0)$. Glue the fibers by $(0,v)\sim(\pi/2,Pv)$ in the angular coordinate. The four values define a section of this rank-four bundle, since a quarter-turn acts by $P$. Each geometric square gives exactly one zero. None reaches $\partial X$.

Suppose the initial section has no zeros. Reparametrize the homotopy to be constant near its ends. Compactness gives a positive lower bound for the norm on a neighborhood of the initial and lateral faces. Smooth the homotopy in local trivializations using a partition of unity, preserving the smooth terminal collar and the nonvanishing near those faces. To obtain transversality, add small multiples of local frame sections multiplied by bump functions supported away from the faces and the terminal end. Finitely many suffice to span each fiber near the remaining potential zeros. The parameterized section is then transverse to zero, and Sard's theorem gives arbitrarily small transverse choices of the coefficients (see~\cite[Ch.~2]{GP}). The zero set avoids all corners and is a compact one-manifold with exactly one boundary point, the terminal square. This contradicts the even boundary count for compact one-manifolds. This proves existence at radius at least $b$, hence at least $r$ by Lemma~\ref{gap}.

\key{Equality case}If $R=F_\tau(r)$, choose $R_j\uparrow R$ with $r<R_j<R$ and use $f_j=\max\{f,d_K-R_j\}$. These functions are negative for $d_K<r$ and positive for $d_K>R_j$, which is all the strict-case argument needs. Their zero squares of radius at least $r$ have a convergent subsequence. The functions converge uniformly to $\max\{f,d_K-R\}$. This limit is negative in $\Omega\subseteq T_R(K)$, positive outside $\overline\Omega$, and zero on $\partial\Omega$ because $d_K\le R$ on $\overline\Omega$. The lower bound prevents collapse.
\end{proof}

\section{Sharpness on nonconvex, nonrectifiable boundaries}\label{sec:4}
\key{A local replacement}Let $p\in\R^2$ and $e>0$. In the closed disk of radius $e$ about $p$, consider the two arms
\[
 \sigma_\pm(t)=p\pm e(1+t)^{-1/2}(-\sin t,\cos t),\qquad 0\le t<\infty.
\]
Together with $p$ they form a simple arc joining the vertical diameter endpoints. Equal radii force equal parameters, at which the arms are opposite. Each arm converges to $p$ and has length at least $\int_0^\infty e(1+t)^{-1/2}dt=\infty$.

Suppose the intersection of a Jordan boundary with the closed disk is an arc joining those endpoints, with its open part inside the disk. Replace that arc by the double spiral. The new boundary is Jordan, and membership in its interior is unchanged outside the closed disk. Indeed the old and new arcs are homotopic relative to their endpoints inside the disk, so the winding number about any exterior point is unchanged.

\key{Regularity}Every nonzero linear projection oscillates on each arm near $p$. Moreover the new curve fails Liouville regularity in the sense of Asano and Ike~\cite{LR}. On any compact smooth subarc a Liouville primitive must have increments given by $\int y\,dx$~\cite[Lemma 6.2]{LR}. Along one arm,
\[
 \int_0^T y(t)x'(t)\,dt=-\frac{e^2}{2}\log(1+T)+O(1).
\]
This follows from $y\,dx=\tfrac12 d(xy)-\tfrac12(x\,dy-y\,dx)$, since translation contributes bounded endpoint terms. A primitive cannot be continuous at $p$. This uses the spiral obstruction of~\cite[Theorem 6.3]{LR}.

\pagebreak[3]\begin{prop}\label{sharp}
For each triple in Theorem~\ref{main} and each $\delta>0$ there is an arc of reach exactly $\tau$ and an admissible nonconvex domain with non-Liouville-regular boundary, containing no straight boundary segment, for which every inscribed square has side less than $\sqrt2\,r+\delta$.
\end{prop}
\begin{proof}
Choose $e>0$ with $3e<\min\{R-r,\delta/\sqrt2\}$. Take a short, nondegenerate circular arc $K$ of radius $\tau$ through the origin, contained in $B(0,e/2)$, with central angle below $\pi$. Its reach is exactly $\tau$. Indeed radial projection is unique for directions in the arc. In other directions a tie between the two endpoints occurs only on the opposite bisector, at distance at least $\tau$. The circle center is at distance $\tau$ from every point of $K$.

 Start with the circle centered at the origin of radius $s=\sqrt{(r+2e)^2+e^2}$. Apply the replacement above with $p=(r+2e,0)$. On that circle the condition $|x-p|\le e$ is exactly $x_1\ge r+2e$, so the cut is a single cap with the required endpoints.

The resulting domain contains $B(0,r+e)$ and lies in $B(0,r+3e)$ by the winding argument. Since $0\in K\subset B(0,e/2)$, we have $T_r(K)\subset B(0,r+e)$ and $B(0,r+3e)\subset T_R(K)$. The boundary consists of circular and spiral pieces, has no line segment and has infinite length. It cannot bound a convex body, whose perimeter would be finite. Every square has diagonal at most $2(r+3e)$, proving the assertion.
\end{proof}
This proves the sharpness assertion of Theorem~\ref{main}. The construction lets the arc length tend to zero and does not establish sharpness for a prescribed long centerline.

\section{A deep inlet with a narrow outward tip}\label{sec:5}
The long arms restrict the curvature scale of any nearby smooth curve. A narrow tip then rules out that scale, while a spiral on the opposite arm destroys Liouville regularity. Figure~\ref{fig:U} shows the construction. Set
\[
 r=1,\qquad R=2.11,\qquad \tau=32,\qquad L=300.
\]
Here $F_{32}(1)>2.1129$. Take the two vertical segments $x=\pm32$, $0\le y\le L$, joined by the lower semicircle of radius $32$ about the origin. Call this arc $K$. Below the horizontal axis radial projection onto the semicircle is nearest. Above it, project onto the nearer vertical segment with height clamped to $[0,L]$. Ties occur at distance at least $32$, with equality at the origin. Thus $\reach K=32$.
\begin{figure}[!hb]\centering
\begin{tikzpicture}[scale=.68]
\def\tube#1#2{\fill[#2] ({-2.4-#1},3.2)--({-2.4-#1},0) arc(180:360:{2.4+#1})--({2.4+#1},3.2) arc(0:180:#1)--({2.4-#1},0) arc(0:-180:{2.4-#1})--({-2.4+#1},3.2) arc(0:180:#1)--cycle;}
\tube{.68}{ink!10}\tube{.32}{sea!21}
\draw[sea,thick](-2.4,3.2)--(-2.4,0)arc(180:360:2.4)--(2.4,3.2);
\draw[clay,thick](-2.76,3.2) .. controls (-2.81,2) and (-2.8,.8) ..(-2.76,0) arc(180:360:2.76) .. controls(2.77,.2)and(2.78,.3)..(2.78,.45)--(3.07,.52)--(2.78,.59) .. controls(2.8,1.8)and(2.79,2)..(2.76,3.2) arc(0:180:.36) ..controls(2,2)and(1.99,1)..(2.04,0)arc(0:-180:2.04) ..controls(-2,1)and(-2,2)..(-2.04,3.2)arc(0:180:.36);
\node[align=center,font=\small] at (0,1.3){open inlet};\draw[ink,->] (0,.9)--(0,-1.65);
\draw[ink,->](-4.35,2.2)node[above,font=\small]{spiral site}--(-2.82,1.6);
\draw[ink,->](4.25,1.45)node[above,font=\small]{tip}--(3.12,.54);
\begin{scope}[shift={(7.1,.35)}]
\draw[ink!35,dashed](0,-2.1)--(0,2.5);\draw[clay,thick](-.06,-2)..controls(-.04,-1)and(0,-.8)..(0,-.36) ..controls(.95,-.21)and(1.5,-.12)..(2,0) ..controls(1.5,.12)and(.95,.21)..(0,.36) ..controls(.02,1.1)and(.04,1.6)..(.04,2.4);
\draw[ink,->](.05,1.38)--(1.98,1.38);\draw[ink!50,dotted](2,0)--(2,1.65);\node[above,font=\small]at(1,1.42){$>1.108$};
\node[below,font=\small]at(1,-1.25){tip detail};
\end{scope}
\end{tikzpicture}
\caption{The dark centerline is $K$. The inner tube is shaded green and the surrounding shell gray. The boundary is drawn in red. The tip extends more than $1.108$ units beyond $x=33.002$. Widths are exaggerated.}\label{fig:U}
\end{figure}
\noindent Put $a=1.001$ and $b_j(y)=a+10^{-4}j\sin(\pi y/L)$, $1\le j\le4$. For $0\le y\le L$ use the four graphs
\begin{align*}
 x&=-32-b_1(y),\quad -32+b_2(y),\quad 32-b_3(y),\quad 32+B(y),\\
 B(y)&=\max\{b_4(y),\ 2.11-200|y-50|-(y-50)^2\}.
\end{align*}
Join the graphs at the bottom by lower semicircles of radii $32\pm a$ and at the top by upper semicircles of radius $a$ centered at $(\pm32,L)$. This is a simple closed curve. Interpolating each width to $a$ keeps all widths between $1$ and $2.11$, so winding numbers on $T_1(K)$ and outside the closed outer tube agree with those for $T_a(K)$.

On the left outer graph use Section~\ref{sec:4} with $e=10^{-4}$ and $p=(-32-b_1(150+e),150)$. Symmetry of $b_1$ gives the diameter endpoints. For $|t|<e$, the horizontal difference from $p$ at height $150+t$ is at most $10^{-4}(\pi/L)^2(e^2-t^2)/2$, by integration of the derivative. The intervening graph therefore lies inside the disk. The disk is strictly in the shell. The modified domain still satisfies both inclusions, since $R<\reach K$ allows each point with $d_K=R$ to move outward along its projection ray to $d_K>R$. Its boundary $\Gamma$ has no straight segment. It has zero planar area and fails Liouville regularity. Theorem~\ref{main} gives side at least $\sqrt2$.

\section{Separation from smooth-reference criteria}\label{sec:6}
For compact sets write $d_H$ for Hausdorff distance. The following estimate is independent of parametrization. It compares the example with the entire family of smooth reference curves.
\begin{prop}\label{sep}
For the curve $\Gamma$ of Section~\ref{sec:5} and every regular closed $C^2$ plane curve $\beta$ of maximum absolute curvature $\kappa$, one has
\[
 d_H(\Gamma,\beta)>\frac{1}{3\kappa}.
\]
\end{prop}
\begin{proof}
Assume the reverse and put $D=1/(3\kappa)>0$. Use unit speed on $\beta$, extended periodically. Starting from any horizontal tangent, travel in both directions for length $3\pi D/2$. Since the tangent turns by at most $s/(3D)$ over length $s$, each branch moves at least
\[
 \int_0^{3\pi D/2}\cos(s/(3D))\,ds=3D
\]
horizontally in its own direction. Thus the two endpoints differ horizontally by at least $6D$.

\key{The top of an arm forces small $D$}The total horizontal span of $\Gamma$ is at most $68.22$, giving $6D\le68.22+2D$ and $D<17.1$. Start the preceding construction at a highest point of $\beta$. Its height is at least $301-D$. Throughout both branches, every point of $\Gamma$ within $D$ of the branch has height at least
\[
 301-(2+3\pi/2)D>180.
\]
All such points lie in the two vertical strips $|x\mp32|\le1.002$. Even after enlargement by $D$ these strips are disjoint. The branches meet at the highest point, so their connected union stays in one strip since $1.002+D<32$. Hence
\[
 6D\le 2(1.002+D),\qquad D\le0.501.
\]
\key{The tip rules out small $D$}At a rightmost point of $\beta$ the tangent is vertical and the first coordinate is at least $34.11-D$. Follow the branch directed away from the height $50$ for length $1.04D$. Its vertical displacement is at least $3D\sin(1.04/3)>1.019D$. Its horizontal loss is at most $\int_0^{1.04D}s/(3D)\,ds<0.181D$. A point $(x,y)$ of $\Gamma$ within $D$ of the endpoint must satisfy
\[
 |y-50|>0.019D,\qquad x\ge34.11-2.181D.
\]
But $2.181D\le1.092681<1.108$, so $x>33.002$. Only the protruding part of the tip reaches that far. On it $x\le34.11-200|y-50|<34.11-3.8D$, a contradiction.
\end{proof}
Both directions of Hausdorff proximity matter here. A winding-one map onto a reference Jordan curve is surjective, so a bound on its displacement gives precisely the two-sided proximity needed for the argument.

\section{Relation to other inscription criteria}\label{sec:7}
\key{Regularity hypotheses}Asano and Ike~\cite[Theorem 1.3 and Corollaries 5.9 and 5.12]{AI} prove prescribed rectangle results for curves admitting a continuous Legendrian lift, including rectifiable and locally monotone curves. Their Remark 5.5 also treats curves of positive area. Section~\ref{sec:4} applies the obstruction of~\cite{LR} to the example in Section~\ref{sec:5}. Its spiral violates the lift hypothesis, while the rest of the boundary consists of finitely many piecewise smooth arcs. The whole curve has zero planar area because each spiral is the union of countably many smooth arcs and its limit point.

\key{Smooth reference curves}Matschke~\cite[Corollary 2.13]{M} uses a $C^0$ distance bound $1/(4\kappa)$ about a smooth reference curve of curvature bounded by $\kappa$. Remark 2.14 there discusses $1/(3\kappa)$. Chambers~\cite{C} uses a winding-one map to a smooth Jordan curve with displacement less than $1/(10\kappa)$. Either proximity assumption would imply $d_H\le 1/(3\kappa)$, since both parametrizations in the former test cover their images and the degree-one map in the latter is onto. Proposition~\ref{sep} excludes both tests for every choice of smooth reference.

\key{Three annular tests}Matschke~\cite[Theorems 1.3, 2.3 and 2.4]{M} considers circular, square and equilateral triangular annuli. A Jordan curve representing a generator encloses the open inner body and lies in the closed outer body. Hence its diameter divided by its minimum width is at most the outer diameter divided by the minimum inner width. In the respective cases these upper bounds are
\[
 1+\sqrt2,\qquad 3\sqrt2,\qquad 2(1+\sqrt3)/\sqrt3.
\]
The curve of Section~\ref{sec:5} has diameter greater than $300$ and horizontal width at most $68.22$. Thus its ratio exceeds $300/68.22>3\sqrt2$. This rules out all three tests, including after a similarity transformation.

\key{What the example shows}The example separates sufficient conditions. In fact it admits a much larger square by an elementary argument. The continuous function
\[
 2s-64-b_1(150+s)-b_4(150+s)
\]
is negative at $33$ and positive at $34$. At a root between them, the heights $150\pm s$ avoid both modifications. The outer graphs have the same respective horizontal coordinates at those heights by reflection symmetry. Their separation is $2s$, so the four points form a square of side greater than $66$. Sharpness comes from Proposition~\ref{sharp}, not from this example.

\key{Scope}The comparisons do not exclude other routes to existence, including more general configuration-space arguments in~\cite{M}. Whether the tube inequality can be substantially relaxed for long arcs remains open in this argument.

\paragraph{Contributions and use of AI} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.

\end{document}